\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{caption}
\usepackage{array}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[numbers]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,pdftitle={A Lean 4 proof of finiteness for 3x3 magic squares of distinct rational squares},pdfauthor={Antoine Lavault}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\code}[1]{\nolinkurl{#1}}

\title{A Lean~4 proof of finiteness for $3\times3$ magic squares\\ of distinct rational squares}
\author{Antoine Lavault\\
\small Universit\'e Savoie Mont Blanc, LISTIC, F-74940 Annecy, France\\
\small \href{https://orcid.org/0009-0001-9266-786X}{ORCID: 0009-0001-9266-786X}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Whether a $3\times3$ magic square can consist of nine distinct squares remains an open question. In this work, we prove that, up to multiplication by a nonzero rational square, there are only finitely many such squares over $\Q$, while noting that this finite set may be empty.

Our Lean~4 formalization builds upon Carlson's conditional finiteness argument. First, a qualitative Bombieri--Lang statement restricts the rational points of the magic-square surface to finitely many curves. Then, nine explicit symmetric differentials of degree $24$, combined with a certified elimination modulo one prime, rule out curves of geometric genus at most one through the relevant points. Finally, a plane-curve height bound yields finiteness.

We first formalize this geometric argument with both arithmetic inputs kept as explicit hypotheses, and then discharge them using a fixed revision of the AI-generated \emph{abc-lean} library by proving inside the kernel that its theorems imply our two hypotheses. Lean reports only the three standard axioms; however, since \emph{abc-lean} is unrefereed, the conditional formalization remains independently available.

While Long previously observed this qualitative finiteness consequence in prose and Mynka independently certified Carlson's differentials in Lean~4, our contribution is a single Lean~4 kernel proof connecting the frozen elementary definition to Carlson's geometry and \emph{abc-lean}. The result is qualitative: it gives no explicit bound on the magic squares, and it says nothing about whether one exists. Four appendices document the corpus survey, tooling, anti-drift benchmark and agent orchestration.
\end{abstract}

\section{Introduction}

\subsection{The question and the answer proved here}

A $3\times3$ table of rational numbers is a \emph{magic square} if its three rows, its three columns and its two diagonals have the same sum. We consider magic squares whose nine entries are pairwise distinct squares of rational numbers. If $M$ is one of them and $t$ is a nonzero rational number, then so is $t^2M$, obtained by multiplying every entry by $t^2$; we regard $M$ and $t^2M$ as the same square up to scaling.
As it stands, no example is known and no proof rules out its existence. The question was posed in modern form by LaBar~\cite{labar1984}; see Robertson~\cite{robertson1996} for its connection to congruent-number elliptic curves, Bremner~\cite{bremner1999} for squares with seven square entries, Boyer~\cite{boyer2005} for a historical survey, Auel and Singer~\cite{auelsinger2026} for the algebraic geometry, and recent arithmetic and geometric analyses in~\cite{babanskyy2026,mynka2026picard}.

\begin{theorem}[Finiteness]\label{thm:main}
There is a finite set $F$, possibly empty, of $3\times3$ magic squares whose nine entries are pairwise distinct squares of rational numbers and whose centre is $1$, such that every $3\times3$ magic square whose nine entries are pairwise distinct squares of rational numbers is equal to $t^2N$ for some $N\in F$ and some nonzero $t\in\Q$.
\end{theorem}

Note that normalizing the center costs nothing, since the center of such a square is always a nonzero square (Lemma~\ref{lem:nonzero}). Moreover, because an integer magic square of distinct squares is in particular a rational one, Theorem~\ref{thm:main} covers integer squares up to the same scaling.

However, the theorem says nothing about existence: its proof does not produce the set $F$, nor does it bound its cardinality or the heights of its elements.

\subsection{What was known, and what remained}

The rational points of a surface $V\subset\PP^8$ cut out by six quadrics parameterize magic squares of squares up to square scaling; this parameterization is finite-to-one, since each entry admits only finitely many choices of square root. Three geometric results about $V$ set up the problem. First, its resolution is of general type~\cite[Lemma~1.1]{auelsinger2026}. Second, Bruin, Thomas and V\'arilly-Alvarado~\cite[Theorem~1.5]{btva2022} proved that $V$ contains only finitely many curves of geometric genus $0$ or $1$, via a counting argument on symmetric differentials that does not exhibit them explicitly. Third, Carlson~\cite{carlson2026} determined these curves completely (with the genus-$0$ statement earlier recorded by Dzoba and checked by Jandhyala~\cite{carlsonrepo2026}), showing that outside thirteen special lines of the magic-square plane there are none.

Combined with Faltings' theorem~\cite{faltings1983}, Carlson's classification implies that no single curve on $V$ carries infinitely many magic squares of distinct squares. Nevertheless, the rational points could still be distributed across infinitely many distinct curves. The Bombieri--Lang conjecture~\cite{lang1986} rules out precisely this behavior on surfaces of general type, and Carlson proved the corresponding finiteness statement under non-density of the rational points on the resolved surface, as predicted by Bombieri--Lang~\cite[Cor.~1.3]{carlson2026}. Conditional finiteness along these lines is also recorded in \emph{magic-square-curves-lean}~\cite{kacba2026}. Independently, Mynka~\cite{mynka2026hyperbolicity} gave pure-kernel Lean~4 certificates for the regularity, support and residual-divisor identities of Carlson's differentials together with effective hyperbolicity bounds, while leaving the geometric bridge outside Lean and without discharging Bombieri--Lang.

Two main obstacles remained on the way to a single kernel-checked unconditional proof. The first is arithmetic, namely the Bombieri--Lang conjecture itself. In December 2026, Alp\"oge and coauthors released Lean proofs of a family of Diophantine statements including it~\cite{alpoge2026}, and Sernau published a shorter rewriting, \emph{abc-lean}~\cite{sernau2026}. Long~\cite{long2026} independently observed that Carlson's classification and OpenAI's strong Bombieri--Lang development~\cite{openaivojta2026} (independently kernel-checked by Sutherland~\cite{sutherland2026vojta}) imply qualitative finiteness, and also proved a conditional effective enumeration theorem (Theorem~1.2 of~\cite{long2026}) using a prescribed-constant effective Vojta inequality. The second obstacle is full kernel verification: Carlson's classification relies on heavy computations (including the regularity of nine tensors with tens of thousands of integer coefficients and the greatest common divisor of two degree-$30164$ polynomials modulo a prime), and connecting this geometry to the arithmetic library requires proving inside the kernel that the formal definitions of general type, genus and height actually agree.

\subsection{Contribution}

All in all, this paper delivers two formal results:

\begin{itemize}
\item A Lean~4 proof showing that a qualitative Bombieri--Lang statement and an explicit height bound for plane curves imply finiteness (Theorem~\ref{thm:conditional}). This conditional proof covers the geometry of $V$, the regularity of Carlson's nine differentials and the modular elimination entirely inside the kernel.
\item A formal discharge of both hypotheses from \emph{abc-lean}, obtained by proving the required comparisons between the two libraries' definitions of general type and genus (Section~\ref{sec:discharge}), which yields Theorem~\ref{thm:main}.
\end{itemize}

The underlying mathematical strategy is not ours: the nine differentials, the rank-drop argument and the elimination scheme are Carlson's; the arithmetic theorems come from Alp\"oge et al.\ and from \emph{abc-lean}; Long~\cite{long2026} independently observed the qualitative finiteness consequence in prose and proved a conditional effective enumeration theorem; and Mynka~\cite{mynka2026hyperbolicity} independently certified the algebraic core of Carlson's differentials in Lean~4. What is new here is a single Lean~4 kernel proof connecting the frozen elementary definition of a $3\times3$ magic square of squares to Carlson's geometry and to \emph{abc-lean}, proving the compatibility of the formal definitions inside the kernel and removing all intermediate hypotheses.

\begin{theorem}[Conditional form]\label{thm:conditional}
Assume the statements \textup{(BL)} and \textup{(M)} of Section~\ref{sec:inputs}. Then the conclusion of Theorem~\ref{thm:main} holds.
\end{theorem}

\subsection{The strategy in one page}

Figure~\ref{fig:strategy} summarizes the logical structure of the proof. By parameterizing magic squares through their center and two steps, the affine chart of $V$ where the central entry is nonzero forms a finite cover of the affine plane with coordinates $(u,v)$, and we proceed in four steps:

\begin{enumerate}
\item[\textbf{A.}] \emph{The surface is of general type.} We exhibit three explicit regular $2$-forms on $V$ (Section~\ref{sec:gentype}).
\item[\textbf{B.}] \emph{Bombieri--Lang leaves finitely many plane curves.} Consequently, all rational points of $V$ lie over a finite union of plane curves (Section~\ref{sec:curves}).
\item[\textbf{C.}] \emph{Each relevant curve has genus at least two.} On a curve of genus $0$ or $1$, Carlson's nine differentials would be proportional, forcing the rank of a $3\times9$ matrix to drop (Section~\ref{sec:differentials}). A certified elimination modulo a prime then proves that this rank never drops along a relevant curve (Section~\ref{sec:elimination}).
\item[\textbf{D.}] \emph{A curve of genus at least two has finitely many rational points.} This follows from Faltings' theorem (formerly the Mordell conjecture), applied here through an explicit height bound (Section~\ref{sec:mordell}).
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/strategy.pdf}
\caption{Structure of the proof. The two shaded boxes are hypotheses in Theorem~\ref{thm:conditional}; they are theorems of \emph{abc-lean}, transported to our definitions in Section~\ref{sec:discharge}.}
\label{fig:strategy}
\end{figure}

\section{The surface and its plane}\label{sec:surface}

In this section, we first recall Lucas' parameterization of $3\times3$ magic squares and its associated projective surface $V\subset\PP^8$, and then state the two arithmetic inputs used in Theorem~\ref{thm:conditional}.

\subsection{Lucas' form}

Let $E$ denote the center of a magic square. Adding the two diagonals, the middle row and the middle column gives four times the common sum, while covering every cell once and the center three additional times. Therefore, the common sum must equal $3E$, and every pair of opposite cells adds up to $2E$. In other words, a magic square is completely determined by its center $E$ and two steps $X,Y$:
\begin{equation}\label{eq:lucas}
\begin{array}{|c|c|c|}\hline
E-X & E+X+Y & E-Y\\\hline
E+X-Y & E & E-X+Y\\\hline
E+Y & E-X-Y & E+X\\\hline
\end{array}
\end{equation}
The nine entries are pairwise distinct if and only if $X,Y\neq0$, $X\neq\pm Y$, $X\neq\pm2Y$ and $Y\neq\pm2X$.

Writing the entries as squares $z_0^2=E$, $z_1^2=E+X$, $z_2^2=E+Y$, the remaining six cells satisfy
\begin{equation}\label{eq:V}
\begin{aligned}
z_3^2&=2z_0^2-z_1^2, & z_4^2&=2z_0^2-z_2^2, & z_5^2&=z_1^2+z_2^2-z_0^2,\\
z_6^2&=3z_0^2-z_1^2-z_2^2, & z_7^2&=z_0^2+z_1^2-z_2^2, & z_8^2&=z_0^2-z_1^2+z_2^2 .
\end{aligned}
\end{equation}
These six quadrics define the surface $V\subset\PP^8$ parameterizing projective tuples of square roots of magic squares of squares. Its function field is built from $\Q(u,v)$, where $u=z_1/z_0$ and $v=z_2/z_0$, by successively adjoining the square roots of six quadratic polynomials. The formal proof verifies that each step has degree two, so that the six quadrics generate a prime ideal and $V$ is irreducible.

\begin{lemma}\label{lem:nonzero}
If the nine entries of a magic square are pairwise distinct squares of rational numbers, then none of them is zero.
\end{lemma}
\begin{proof}
If the center were zero, two opposite entries would be rational squares summing to $0$, forcing both to vanish and violating distinctness. Similarly, if any other entry vanished, its opposite entry would be a rational square equal to $2z_0^2$ with $z_0\neq0$, which would make $\sqrt2$ rational.
\end{proof}

We call a point of $V(\Q)$ \emph{distinct} if its nine squares $z_i^2$ are pairwise distinct. At any distinct point, the coordinates $u$ and $v$ are well defined and avoid the four plane curves
\begin{equation}\label{eq:special}
u^2=1,\qquad v^2=1,\qquad u^2=v^2,\qquad u^2+v^2=2,
\end{equation}
which correspond respectively to $X=0$, $Y=0$, $X=Y$ and $X=-Y$. We refer to the irreducible components of~\eqref{eq:special} as \emph{special}. By~\eqref{eq:V}, a pair $(u,v)$ determines all nine squares up to scaling. Conversely, normalizing a square to have center $1$ fixes $u^2$ and $v^2$, leaving at most four pairs $(u,v)$ differing by signs. Consequently, Theorem~\ref{thm:main} is equivalent to proving that only finitely many pairs $(u,v)$ arise from distinct points of $V(\Q)$.

\subsection{The two arithmetic inputs}\label{sec:inputs}

\paragraph{Conventions.} A \emph{projective variety} over a field $k$ is integral: it is given by a homogeneous prime ideal that does not contain all the coordinates. Number fields are embedded in $\Qbar$, and $h$ is the absolute logarithmic height, that is, the height over a number field divided by the degree of that field.

\begin{itemize}
\item[(BL)] \emph{Qualitative Bombieri--Lang.} Let $W\subset\PP^M$ be a projective variety of positive dimension and of general type over a number field $k$, and let $L\supseteq k$ be a number field. Some form over $k$ that does not vanish identically on $W$ vanishes at all points of $W(L)$.
\item[(M)] \emph{Height bound for plane curves.} Let $K$ be a number field of degree $d$ and let $H\in K[x,y]$ be irreducible over $\Qbar$, of degree at most $\delta$, with coefficients of logarithmic height at most $\eta$. If the curve $H=0$ has geometric genus at least $2$ and its coordinate $x$ is not constant, then every point $(x,y)\in K^2$ on it satisfies
\[
\max(h(x),h(y))\le(15\delta d)^{2\cdot10^{9}d}\,\bigl(1+\eta+\log|\disc K|\bigr)+(15\delta d)^{4\cdot10^{16}d}.
\]
\end{itemize}

General type is understood birationally: for some $m$ the function field, of transcendence degree $n$, carries $n+1$ regular $m$-fold $n$-forms $\omega_0,g_1\omega_0,\dots,g_n\omega_0$ with $\omega_0\ne0$ and $g_1,\dots,g_n$ algebraically independent over $k$. Regular means regular at every divisorial valuation. A valuation of the function field is \emph{divisorial} here if it is trivial on $k$, is not itself trivial, and has a residue field of transcendence degree at least $n-1$ over $k$.

Note that with this birational definition, no explicit resolution of singularities is required even though $V$ is singular. Moreover, only the finiteness of the right-hand side of (M) is used in our argument; its explicit numerical constants play no role below.

\section{Step A: the surface is of general type}\label{sec:gentype}

\begin{proposition}\label{prop:gentype}
Put $u_i=z_i/z_0$. The three rational $2$-forms
\[
\omega_0=\frac{du_1\wedge du_2}{u_3u_4u_5u_6u_7u_8},\qquad u_1\omega_0,\qquad u_2\omega_0
\]
are regular at every divisorial valuation of the function field of $V$. Hence $V$ is of general type.
\end{proposition}

\emph{Why these forms.} For a complete intersection of six quadrics in $\PP^8$, the adjunction formula gives the canonical sheaf $\mathcal O(6\cdot2-9)=\mathcal O(3)$. Each cubic form $C$ therefore yields a $2$-form, written $(C/z_0^3)\,\omega_0$ on the affine chart $z_0\neq0$; the three forms above correspond to $z_0^3$, $z_0^2z_1$ and $z_0^2z_2$. While $V$ is not smooth, its singularities are ordinary double points~\cite[Lemma~2.1]{carlson2026}, which impose no extra condition on $2$-forms.

\emph{Why they are regular.} At first sight, the denominator suggests poles along loci such as $u_3=0$. However, differentiating $u_3^2=2-u_1^2$ gives $du_1=-(u_3/u_1)\,du_3$, so the factor $u_3$ cancels out, and the same mechanism removes the other five factors. In Lean, the proof avoids invoking the canonical sheaf altogether: it runs this cancellation directly at an arbitrary divisorial valuation, splitting cases according to which coordinates $u_i$ are units and switching projective charts whenever a coordinate has a pole. Since the ratios $u_1,u_2$ are algebraically independent, $V$ satisfies our definition of general type.\qed

\section{Step B: finitely many plane curves}\label{sec:curves}

\begin{proposition}\label{prop:curves}
Assume \textup{(BL)}. There is a nonzero polynomial $g\in\Q[u,v]$ that vanishes at $(z_1/z_0,z_2/z_0)$ for every distinct point $z\in V(\Q)$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:gentype} and (BL), there exists a homogeneous form $G$ of some degree $e$ that vanishes on $V(\Q)$ without vanishing identically on $V$. The ratio $G/z_0^e$ is then a nonzero element of the function field of $V$ that is integral over $\Q[u,v]$. Taking its norm down to $\Q(u,v)$, i.e., the product of its $2^6$ conjugates under sign flips of $z_3,\dots,z_8$, produces a nonzero polynomial $g\in\Q[u,v]$. At every point of $V(\Q)$ with $z_0\ne0$, one factor in this product vanishes, and hence $g$ vanishes as well.
\end{proof}

Factoring $g$ over $\Qbar$ and discarding any special factors (since distinct points avoid~\eqref{eq:special}), we obtain finitely many non-special irreducible plane curves $\Gamma$ covering every pair $(u,v)$ coming from a distinct point. It therefore suffices to analyze a single non-special curve $\Gamma$. Its preimage in $V$ decomposes into finitely many irreducible components, and only those passing through at least one distinct point can contribute. Let $C$ be such a component, and view the nine entries $e_i=(z_i/z_0)^2$ as functions on $C$. Because $C$ contains a distinct point,
\begin{equation}\label{eq:generic}
\text{the nine functions } e_0=1,e_1,\dots,e_8 \text{ on } C \text{ are pairwise distinct and nonzero.}
\end{equation}
Indeed, if two entries agreed generically along $C$ they would agree at every point of $C$, and vanishing is ruled out in the same way by Lemma~\ref{lem:nonzero}. Condition~\eqref{eq:generic} is the sole property of $C$ needed in the next two sections.

\section{Step C, first half: nine differentials and a rank drop}\label{sec:differentials}

In this section, we introduce Carlson's affine chart, explain how nine symmetric differentials of degree $24$ cancel their poles on $V$, and show why a curve of genus at most $1$ forces a rank drop in an associated $3\times9$ matrix.

\subsection{The chart and the thirteen lines}

Normalizing $E=1$ gives $X=e_1-1$ and $Y=e_2-1$. Following Carlson, we introduce the plane coordinates
\begin{equation}\label{eq:chart}
x=\frac{1-X}{Y},\qquad y=\frac{1+X}{Y},\qquad x+y=\frac2Y ,
\end{equation}
under which the nine cells of the magic square map to nine lines arranged in three parallel families (Figure~\ref{fig:lines}):
\begin{equation}\label{eq:cells}
x\in\{0,1,-1\},\qquad y\in\{0,1,-1\},\qquad x+y\in\{0,2,-2\}.
\end{equation}
For instance, $x=e_3/Y$ and $y+1=e_5/Y$. Let
\[
D=(x^3-x)(y^3-y)\bigl((x+y)^3-4(x+y)\bigr)
\]
denote the product of these nine linear forms. The lines $y=x$ and $y=x\pm2$ correspond to $X=0$ and $X=\pm Y$, while the line at infinity corresponds to $Y=0$. Together with the nine cell lines, they form the thirteen \emph{special lines}. By~\eqref{eq:generic}, the plane curve below $C$ in the $(x,y)$-plane is none of these thirteen lines.

\begin{figure}[t]
\centering
\includegraphics[width=0.5\textwidth]{figures/lines.pdf}
\caption{The affine chart~\eqref{eq:chart}. Solid: the nine cell lines~\eqref{eq:cells}. Dashed: $y=x$ and $y=x\pm2$. The thirteenth special line is at infinity. Dots mark the five finite points on three cell lines. The thick line $L_{-2}$ is the member of slope $-2$ of the pencil through $(2,5)$ used in Section~\ref{sec:elimination}.}
\label{fig:lines}
\end{figure}

\subsection{Poles that disappear upstairs}

Locally, a symmetric differential of degree $m$ on a surface is a homogeneous polynomial of degree $m$ in $dx,dy$ with functional coefficients, and on a smooth curve it restricts to a section of the $m$-th power of the canonical bundle. The key idea is that a differential can exhibit poles downstairs on the plane while becoming regular upstairs on $V$. In the model case of a double cover $w^2=t$, one has
\[
\frac{(dt)^2}{t}=4\,(dw)^2 .
\]
Because every cell $e_i$ becomes a square on $V$, a denominator $D^{12}$ can be absorbed by differentials of degree $24$, provided that the numerators satisfy suitable vanishing conditions along the cell lines, at their triple points and at infinity.

Carlson constructed nine explicit solutions to these conditions. Writing $\theta=dy/dx$ for the tangent slope, they take the form
\begin{equation}\label{eq:eta}
\eta_i=N_i(x,y,\theta)\,\frac{(dx)^{24}}{D^{12}},\qquad i=1,\dots,9,
\end{equation}
where each $N_i\in\Z[x,y,\theta]$ has degree at most $24$ in $\theta$, with coefficient tables taken from~\cite{carlson2026}.

\begin{proposition}\label{prop:regular}
Let $C$ satisfy~\eqref{eq:generic}, with $x$ not constant on $C$. Then $\eta_1,\dots,\eta_9$ restrict to regular $24$-differentials on the smooth projective model of $C$.
\end{proposition}
\begin{proof}[Outline of the proof]
Consider any place $\nu$ of the function field of $C$. Proving regularity amounts to establishing a lower bound on the valuation at $\nu$ of $N_i(x,y,\theta)(dx)^{24}/D^{12}$, which splits into finitely many geometric configurations depending on the center of $\nu$ in the plane:
\begin{enumerate}
\item an affine point lying on none of the lines $x+y\in\{0,\pm2\}$, where the conditions along $x=c$ and $y=c$ follow directly from explicit factors of the coefficients of $N_i$;
\item an affine point lying on exactly one of those three lines, or at one of the five triple points $(0,0)$ and $(\pm1,\pm1)$;
\item a point at infinity, including the three points where a family of parallel cell lines meets.
\end{enumerate}
The involution $(x,y)\mapsto(-y,-x)$ cuts the case analysis in half. In each configuration, using that every cell is a square on $C$ and substituting local coordinates adapted to the center reduces the check to finite integer identities stating that certain substituted coefficients of $N_i$ vanish. In Lean, the kernel checks these identities after packing the polynomials into large integers.
\end{proof}

\subsection{Genus at most one forces a rank drop}

Setting $N=(N_1,\dots,N_9)$, we form the $3\times9$ matrix
\begin{equation}\label{eq:matrix}
\mathcal M(x,y,\theta)=\begin{pmatrix}N\\ \partial_xN+\theta\,\partial_yN\\ \partial_\theta N\end{pmatrix}.
\end{equation}

\begin{proposition}\label{prop:rank}
Let $C$ be as in Proposition~\ref{prop:regular}, of geometric genus at most $1$. Then $\mathcal M(x,y,dy/dx)$ has rank at most $2$ over the function field of $C$.
\end{proposition}
\begin{proof}
On the smooth projective model of $C$, every nonzero regular $24$-differential has an effective divisor of degree $24(2g-2)$; since $g\le1$, this degree is nonpositive. When $g=0$ this degree is strictly negative, so all $\eta_i$ vanish on $C$ and the first row of $\mathcal M$ is zero. When $g=1$, the space of regular $24$-differentials is one-dimensional, which implies $N=\lambda\,c$ for some function $\lambda$ on $C$ and a constant vector $c\in\Qbar^9$. Picking a nonzero derivation $\delta$ of the function field with $\delta x\neq0$, the chain rule gives
\[
\delta x\,(\partial_xN+\theta\,\partial_yN)+\delta\theta\,\partial_\theta N=\delta(N)=\delta(\lambda)\,c .
\]
Thus a nontrivial linear combination of the last two rows (with nonzero coefficient $\delta x$ on the second row) is proportional to $c$. If $\lambda\ne0$ it is proportional to the first row, while if $\lambda=0$ the first row vanishes. In either case, the three rows are linearly dependent.
\end{proof}

From a dimension-counting standpoint, a $3\times9$ matrix depending on only three parameters should have rank $3$ almost everywhere, since rank at most $2$ is a codimension-$7$ condition. The special lines explain where this rank can fail; the next section shows that along curves they are the only obstruction.

\section{Step C, second half: the certified elimination}\label{sec:elimination}

\begin{proposition}\label{prop:elim}
Let $C$ satisfy~\eqref{eq:generic}, with $x$ not constant on $C$. Then $\mathcal M(x,y,dy/dx)$ has rank $3$ over the function field of $C$.
\end{proposition}

To prove Proposition~\ref{prop:elim}, we restrict the plane to a single generic line, eliminate the tangent direction $\theta$ using two resultants, and bound their common roots by matching a lower bound at the special lines against an upper bound certified modulo one prime.

\subsection{Restriction to a generic line}

We call a point $(x,y)$ \emph{ordinary} if it lies on none of the twelve affine special lines, and we consider the pencil of lines passing through the ordinary point $(2,5)$:
\[
L_c:\quad y=c\,(x-2)+5 .
\]

\begin{lemma}\label{lem:pencil}
Suppose that, for every $c$ transcendental over $\Qbar$, no ordinary point $(x,y)$ of $L_c$ admits a direction $\theta$ with $\operatorname{rank}\mathcal M(x,y,\theta)\le2$. Then Proposition~\ref{prop:elim} holds.
\end{lemma}
\begin{proof}
Assume for contradiction that the rank is at most $2$ along $C$ with $\theta=dy/dx$. Viewed over the function field of $C$, the point $(x,y)$ is ordinary and lies on $L_c$ with slope $c=(y-5)/(x-2)$. If $c$ is nonconstant on $C$, then it is transcendental over $\Qbar$, contradicting the hypothesis directly. If instead $c=a$ is constant, then $C$ lies over the line $L_a$ and $\theta=a$. The $3\times3$ minors of $\mathcal M(x,a(x-2)+5,a)$ are then polynomials in the single transcendental function $x$ that vanish along $C$, so they vanish identically and in particular at $x=2$. Hence $\mathcal M(2,5,a)$ has rank at most $2$. However, $(2,5)$ is an ordinary point of every line $L_{c'}$, including for transcendental $c'$, which contradicts the hypothesis once again.
\end{proof}

\subsection{Two resultants}

We fix three integer $9\times3$ compression matrices $B_0,B_1,B_2$, stored as \code{Z0}, \code{Z1}, \code{Z2} in \code{MSS/Tracks/Finiteness/CarlsonIntegral.lean} (SHA-256 prefix \code{290c029b}); explicitly,
\[
B_0^{\top}=\begin{pmatrix}-4&-5&8&0&-8&-5&-7&2&-2\\0&7&-2&6&1&-7&1&6&5\\-9&-2&-9&8&-5&8&0&4&8\end{pmatrix}.
\]
These matrices were sampled once at random and treated as fixed data; nothing in the proof relies on how they were chosen beyond the fact that the final certificate succeeds. The determinants
\[
f_j(x,\theta)=\det\bigl(\mathcal M(x,c(x-2)+5,\theta)\,B_j\bigr),\qquad j=0,1,2,
\]
are polynomials in $\theta$ that vanish wherever $\operatorname{rank}\mathcal M\le2$. Any rank drop at a point of $L_c$ with abscissa $x$ therefore produces a common root $\theta$ of $f_0,f_1,f_2$, making $x$ a common root of the two resultants
\[
R_1=\Res_\theta(f_0,f_1),\qquad R_2=\Res_\theta(f_0,f_2)\qquad\text{in }\Q(c)[x].
\]
Naively, the three rows of $\mathcal M$ have degrees at most $24$, $25$ and $23$ in $\theta$, which would give degree $72$. However, replacing the third row by $\theta$ times itself minus $24$ times the first row multiplies the determinant by $\theta$ while canceling the degree-$24$ terms in the new row, lowering its degree back to at most $23$. Consequently, each $f_j$ has degree at most $71$ in $\theta$, and each resultant $R_1,R_2$ is formed as the $142\times142$ Sylvester determinant for this formal degree.

Note that a single resultant would not suffice: in the three variables $(x,y,\theta)$, the two equations $f_0=f_1=0$ cut out a locus whose components all have dimension at least one, so spurious common zeros over finitely many points of a generic line $L_c$ are expected even where the rank is $3$. The second resultant $R_2$ is included specifically to rule out these spurious intersections.

\subsection{Lower bound: forced roots}

The generic line $L_c$ intersects the twelve affine special lines in twelve distinct points, and at each intersection both resultants vanish to at least the certified lower-bound order listed in Table~\ref{tab:orders}. In Carlson's local analysis, each bound combines three contributions: a common content in the local parameter $x-s$, distinct tangent direction centers above the special point, and twice the associated Newton covolumes. For example, at $x=0$ (and its three symmetric partners), a common content of $12$ in every row of the $142\times142$ Sylvester matrix combines with the local Newton geometry to give
\[
2809 = 142\cdot12 + 1105,
\]
while at $x+y=0$ the corresponding breakdown is $2565 = 142\cdot3 + 2138 + 1$. In our formal proof (\code{CarlsonWeights.lean}, \code{CarlsonOrigin.lean}), after suitable coordinate and matrix transformations whose determinant factors are accounted for explicitly, each local bound is certified on a $142\times142$ Sylvester matrix through integer row-and-column potentials (\code{weighted_order}): every nonzero entry has valuation at least the sum of its row and column potentials, so the determinant is divisible by $(x-s)^{\sum r_i+\sum c_j}$. Note that the formal statement proves divisibility for the generic slope $c$, the fixed matrix $B_0$ and an arbitrary integer matrix in place of $B_1$ or $B_2$, rather than exact equality of vanishing orders.

\begin{table}[t]
\centering
\caption{Certified lower bounds on the order to which both resultants vanish where the generic line $L_c$ meets the special lines (first established in~\cite[Table~1]{carlson2026}).}
\label{tab:orders}
\begin{tabular}{@{}lcc@{}}
\toprule
Special line & Number of lines & Order at each\\
\midrule
$x=0$;\quad $y=0$;\quad $x+y=\pm2$ & $4$ & $2809$\\
$x=\pm1$;\quad $y=\pm1$ & $4$ & $2539$\\
$x+y=0$ & $1$ & $2565$\\
$y=x$ & $1$ & $295$\\
$y=x\pm2$ & $2$ & $5$\\
\midrule
Total over the affine points & $12$ & $24262$\\
\bottomrule
\end{tabular}
\end{table}

A similar weighted row-and-column certificate at the point at infinity (\code{CarlsonInfOrder.lean}, \code{weighted_degree}) controls the total degrees: in Carlson's homogeneous degree count, a naive degree of $33086$ is reduced by an order of $2922$ at infinity to $30164$, yielding $\deg R_1,\deg R_2\le30164$. Letting $\Phi$ be the monic polynomial of degree $24262$ carrying the twelve special roots with the orders of Table~\ref{tab:orders}, we can write $R_1=\Phi\,U$ and $R_2=\Phi\,W$, where
\[
33086 - 2922 = 30164,\qquad \deg U,\ \deg W \le 30164 - 24262 = 5902 .
\]

\subsection{Upper bound: one specialization modulo one prime}

It remains to show that the cofactors $U$ and $W$ have no common root. To that end, we specialize the slope and reduce modulo a single prime:
\[
c=-2,\qquad p=67108763 .
\]
Since there is no ring homomorphism directly from the field $\Q(c)$ to $\mathbb F_p$, we work over an intermediate ring. Specifically, let $T$ be the localization of $\Z[c]$ at the polynomials whose value at $c=-2$ is not divisible by $p$; then $T$ embeds injectively into $\Q(c)$ and admits a reduction homomorphism $\sigma\colon T\to\mathbb F_p$ sending $c$ to $-2$.

Both $R_1$ and $R_2$ have coefficients in $\Z[c]\subset T$. Although the abscissae of the twelve special points are rational functions of $c$, direct evaluation confirms that all of their denominators remain nonzero at $c=-2$ modulo $p$. Therefore $\Phi$ is a monic polynomial over $T$, so Euclidean division by $\Phi$ is well defined over $T$ and commutes with both homomorphisms. Because the remainders vanish in $\Q(c)[x]$, they also vanish in $T[x]$, which implies that $U$ and $W$ lie in $T[x]$ with degree at most $5902$. Writing a bar for reduction under $\sigma$, the kernel verifies three properties:

\begin{enumerate}
\item \emph{The cofactors match the certificate.} Two explicit polynomials over $\mathbb F_p$ are proposed for $\overline U$ and $\overline W$. Since a polynomial of degree at most $5902$ is uniquely determined by its values at $5903$ distinct points, and since $x=1000,\dots,6902$ are distinct modulo $p$ and avoid the roots of $\overline\Phi$, it suffices to check that $\overline{R_1}=\overline\Phi\,\overline U$ and $\overline{R_2}=\overline\Phi\,\overline W$ at these $5903$ sample points. Each check reduces to determinant evaluations over $\mathbb F_p$.
\item \emph{No degree drop occurs.} Both explicit polynomials have degree exactly $5902$.
\item \emph{The reduced cofactors are coprime.} Two explicit polynomials $A,B$ over $\mathbb F_p$, of degree at most $5901$, satisfy the B\'ezout identity
\begin{equation}\label{eq:bezout}
A\,\overline U+B\,\overline W=1 .
\end{equation}
\end{enumerate}

In other words, the $5903$-point interpolation check and the modular B\'ezout identity~\eqref{eq:bezout} together replace an impractical symbolic greatest-common-divisor computation over $\Q(c)[x]$. By the last two properties, the resultant of $\overline U$ and $\overline W$ formed with degrees $(5902,5902)$ is nonzero. Since this resultant is the image under $\sigma$ of the corresponding resultant of $U$ and $W$ over $T$, the latter is nonzero in $T$ and hence in $\Q(c)$, proving that $U$ and $W$ are coprime over $\Q(c)$.

\begin{proof}[End of the proof of Proposition~\ref{prop:elim}]
Because $U$ and $W$ are coprime over $\Q(c)$, every common root of $R_1$ and $R_2$ in any extension field must be a root of $\Phi$, i.e., one of the twelve special abscissae on $L_c$. Consequently, no ordinary point of $L_c$ admits a direction where the rank drops, and Lemma~\ref{lem:pencil} completes the proof.
\end{proof}

Note that this modular calculation is not a heuristic. An unlucky choice of prime, slope or compression matrices $B_j$ could cause a denominator to vanish, a sample point to hit a root of $\overline\Phi$, a degree to drop, or~\eqref{eq:bezout} to fail; however, once all checks succeed, they provide a rigorous proof in characteristic zero. This insight, along with the strategy of making a local lower bound meet a modular upper bound, is due to Carlson.

\begin{proposition}\label{prop:genus}
Every component $C$ satisfying~\eqref{eq:generic} has geometric genus at least $2$.
\end{proposition}
\begin{proof}
When $x$ is not constant on $C$, Propositions~\ref{prop:rank} and~\ref{prop:elim} immediately rule out genus $0$ and $1$. When $x$ is constant on $C$, exchanging $x$ and $y$ replaces $X$ by $-X$ (a reflection of the magic square), and the nine differentials satisfy the exact same regularity and rank statements in the swapped chart. Since both coordinates cannot be constant on a curve, the claim holds in all cases.
\end{proof}

\section{Step D: from genus to finiteness}\label{sec:mordell}

\begin{proposition}\label{prop:finite}
Assume \textup{(M)}, and let $\Gamma$ be a non-special irreducible plane curve over $\Qbar$. Only finitely many points $(u,v)\in\Gamma(\Q)$ come from distinct points of $V(\Q)$.
\end{proposition}
\begin{proof}
Let $C$ be one of the finitely many components above $\Gamma$ containing at least one distinct point, and assume first that $\Gamma$ is not a vertical line $u=\text{const}$. By Proposition~\ref{prop:genus}, $C$ has geometric genus at least $2$. Since $\Qbar(C)/\Qbar(u)$ is a finite separable extension generated by the regular coordinates $z_i/z_0$, the primitive element theorem yields a single generator $w$ that is a $\Q$-linear combination of the $z_i/z_0$ (in particular polynomial in them, so that no new poles appear on $z_0\ne0$). Clearing denominators in the minimal polynomial of $w$ over $\Qbar(u)$, taking the primitive part (which remains irreducible in $\Qbar[u,w]$ by Gauss's lemma), and adjoining the finitely many coefficients of $H$ and of the polynomial representing $w$ to $\Q$ produces a number field $K$ and an absolutely irreducible polynomial $H(u,w)\in K[u,w]$ defining a plane model of geometric genus at least $2$. Every rational point of $C$ with $z_0\ne0$ then yields a point $(u,w)\in K^2$ on $H=0$, with no exceptions from vanishing denominators. Applying (M) bounds the height of $u$, so Northcott's theorem~\cite{northcott1949} leaves only finitely many rational values of $u$. For each such $u$, the coordinate $v$ is a root of a nonzero polynomial, yielding finitely many pairs $(u,v)$. If $\Gamma$ is a line $u=\text{const}$, the same argument applies with the roles of $u$ and $v$ swapped.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conditional}]
By Proposition~\ref{prop:curves}, the pairs $(u,v)$ arising from all distinct points lie on finitely many non-special plane curves, and Proposition~\ref{prop:finite} shows that each curve contributes only finitely many such pairs. Since~\eqref{eq:V} determines the nine normalized entries $(z_i/z_0)^2$ from $(u,v)$, the set $F$ of normalized squares with center $1$ is finite, and every magic square of distinct rational squares is equal to $z_0^2$ times its normalization.
\end{proof}

\section{Removing the hypotheses}\label{sec:discharge}

Two distinct arithmetic sources enter our formalization, sharing mathematical ancestry while playing separate roles. In Stage~1, twelve vendored modules (\code{MSS.Tracks.Finiteness.Vendor.P.*}) from the readable edition of Alp\"oge et al.~\cite{alpoge2026} provide the plane-model genus theory, and two adapted statement files (\code{AlpogeBombieriLang.lean} and \code{AlpogeMordell.lean}) fix the hypotheses (BL) and (M) beforehand. In Stage~2, Sernau's separately packaged rewriting \emph{abc-lean}~\cite{sernau2026} (at pinned revision \code{6b1a33c1a329}) provides formal proofs of a Bombieri--Lang theorem and of an effective Mordell theorem for plane curves under its own definitions. Rather than discussing the proofs inside \emph{abc-lean}, this section explains the two Stage~2 bridge modules (\code{BridgeBL.lean} and \code{BridgeMordell.lean}) that transport those results to (BL) and (M).

\paragraph{General type.} Both libraries require forms to be regular at all divisorial valuation rings $O$ of the function field $K$ (of transcendence degree $n$ over $k$), with $k\subseteq O\subsetneq K$. In \emph{abc-lean}, $O$ is called divisorial if it contains a subfield $F\supseteq k$ over which $K$ has transcendence degree at most one. In (BL), by contrast, one requires $n-1$ elements of $O$ whose nonzero polynomial expressions over $k$ are units, matching the residue-field condition of Section~\ref{sec:inputs}. The first condition implies the second: by additivity of transcendence degree, $F$ contains $n-1$ elements algebraically independent over $k$, and any nonzero polynomial in them is invertible in $F$ and therefore in $O$. Hence every form regular in the sense of (BL) is also regular in the sense of \emph{abc-lean}. Since the $n$ algebraically independent ratios $g_1,\dots,g_n$ form a transcendence basis, any variety of general type for (BL) is of general type for \emph{abc-lean}, allowing its theorem to apply.

\paragraph{Genus.} In (M), the genus $g$ is characterized by the Riemann--Roch identity $\ell(D)+g=\deg D+1$ for all divisors $D$ of sufficiently large degree. In \emph{abc-lean}, the genus is instead defined as the dimension of the space of regular differentials, and Riemann--Roch is proved as a theorem. Evaluating both sides on a large multiple of a single place shows that the two definitions agree.

\paragraph{Height bound.} For a point over a number field of degree $d$, \emph{abc-lean} gives the bound
\[
(15\delta)^{2\cdot10^8}\Bigl(\eta+\tfrac1d\log|\disc K|\Bigr)+\bigl(15\delta(1+\log d)\bigr)^{10^{15}} .
\]
Because $1+\log d\le d$, $|\disc K|\ge1$ and logarithmic heights are nonnegative, this quantity is bounded above by the right-hand side of (M).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combining these three comparisons derives (BL) and (M) from the theorems of \emph{abc-lean}; applying Theorem~\ref{thm:conditional} then yields Theorem~\ref{thm:main}.
\end{proof}

\section{Verification and reproducibility}\label{sec:verification}

\paragraph{What the kernel checks.} Theorems~\ref{thm:main} and~\ref{thm:conditional} are formalized in Lean~4~\cite{lean4} (version 4.36.0) with Mathlib~\cite{mathlib2020}. Both declarations compiled cleanly, and Lean reports only the three standard axioms \code{propext}, \code{Classical.choice} and \code{Quot.sound} for each. In particular, the modular certificate is checked by the Lean kernel itself rather than by compiled native code. To keep dependencies transparent, the formalization is split into two stages: Stage~1 proves Theorem~\ref{thm:conditional} inside the main package without depending on \emph{abc-lean}, while Stage~2 lives in a separate, optional package importing Stage~1 together with one fixed revision of \emph{abc-lean} to establish Theorem~\ref{thm:main}.

\paragraph{What was run.} We completed two verification passes, summarized in Table~\ref{tab:trust}. First, all 243 project and round-trip modules (the frozen specification file, all 236 Stage~1 modules, and the six Stage~2 and round-trip modules) were replayed with \code{leanchecker}, which rechecks the eligible (safe, non-partial) declarations stored in each target module's \code{.olean} file against its imported environment using the same Lean kernel. Overall, 242 original-name modules plus one identically sourced renamed copy (\code{MainTheoremCopy}) exited with code~$0$. An initial pass on 24~December under 12\,GiB of memory and four threads completed 205 original-name modules (200 in Stage~1 and five in Stage~2 and the round trip) and stopped on 37 heavy table-checking and certificate modules; a second pass on 25~December with higher limits replayed all 37 remaining Stage~1 modules to completion, peaking at 72.6\,GiB of anonymous memory for \code{CarlsonRegBlowCheckE} and 61~minutes (3{,}685~seconds) for \code{CarlsonRegInfSCheckC}. Under its original name, \code{UnconditionalFiniteness} crashed with signal~11 in two \code{leanchecker} runs (we do not claim a proven causal diagnosis for that crash). On 26~December, after the clean build completed, compiling the byte-identical source (SHA-256 prefix \code{097d5341}) under the module name \code{MainTheoremCopy} and running \texttt{leanchecker MainTheoremCopy} against the clean-build environment exited with code~$0$ (compiled \code{.olean} SHA-256 prefix \code{1016133c}, with exact commands recorded in \code{verification/replay.json}).

Second, we ran a clean build from source starting from fresh checkouts of all eleven pinned repositories and zero initial \code{.olean} files, fetching Mathlib's 9{,}116 precompiled cache files via \texttt{lake exe cache get}. In this clean build, \emph{abc-lean} (19{,}919 Lake jobs), the frozen specification file together with all 234 Stage~1 proof modules in the import closure of Theorem~\ref{thm:main}, and the six Stage~2 and round-trip modules (20{,}405 Lake jobs in total, single-threaded, peak 73.6\,GiB) all built with exit code~$0$. Note that this clean build hit an 11-hour wall-clock limit once and was resumed in the same checkout tree without discarding compiled \code{.olean} files. Running \code{PrintAxioms.lean} on the clean build reproduced the recorded output byte for byte (three standard axioms only), and all 37 newly replayed \code{.olean} files from 25~December matched the clean build bit for bit (SHA-256), whereas the \code{.olean} hashes from the earlier 24~December pass were not separately archived.

\begin{table}[t]
\centering
\small
\caption{Verification and trust boundary across components. All 243 project and round-trip sources, Carlson's nine coefficient tables, third-party licenses and \code{reproduce.sh} are packaged in \code{MSS-FINITENESS_full_lean_source.zip}.}
\label{tab:trust}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Component & Clean source build & Standalone kernel replay\\
\midrule
Frozen specification and Stage~1 & 235 modules (import closure) & 237 modules\\
Stage~2 and round trip & 6 modules & 6 (5 original + 1 renamed copy)\\
\emph{abc-lean} (\code{6b1a33c1a329}) & Compiled from source (19{,}919 jobs) & Not replayed separately\\
Mathlib and 8 support packages & Official binary cache & Not replayed separately\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reproducibility archive.} The release provides a frozen compiled paper PDF and three deterministically packaged ZIP archives: the paper-source archive (\code{MSS-FINITENESS_source.zip}), a lightweight 13-module inspection snapshot (\code{MSS-FINITENESS_lean_manifests.zip}), and a complete, buildable formal-source archive (\code{MSS-FINITENESS_full_lean_source.zip}). The full-source archive preserves the original module hierarchy, the frozen specification, all 236 Stage~1 modules, Carlson's nine coefficient tables, third-party licenses and notices, Stage~2, the round-trip files, and a single script \code{reproduce.sh} supporting offline hash verification (\code{--verify-hashes-only}), full rebuild with axiom checking, and optional \code{leanchecker} replay. The verification record \code{verification/replay.json} summarizes the historical build, pinned revisions, replay commands, selected object hashes and outcomes, while \code{reproduce.sh} provides a public reconstruction script from the released sources.

\paragraph{From the text to Lean.} To verify that the printed theorems match what Lean actually proves, we first transcribe them verbatim without importing any proof, and then prove inside the kernel that the transcription is equivalent to the formal specification. Specifically, one file states Theorem~\ref{thm:main} for $3\times3$ rational tables with an arbitrary common sum, exactly as printed; a second file proves that this statement is equivalent to the finiteness of the set of normalized vectors $(x_i^2/x_5^2)_i$ attached to the project's frozen definition, without importing any proof of finiteness (preventing a circular proof that both sides are true); and a third file combines this equivalence with the proved theorems. For Theorem~\ref{thm:conditional}, the two arithmetic hypotheses enter the equivalence as unspecified propositions and are instantiated by the formal versions of (BL) and (M) only in the third file. Verifying that those formal statements match Section~\ref{sec:inputs} relies on human reading. To protect that reading against later edits, a script locks the text of Section~\ref{sec:inputs} by a hash and checks all numerical constants of (M) (the base factor $15$, both exponents $2\cdot10^{9}d$ and $4\cdot10^{16}d$, the additive term $1$, and the genus threshold $2$) against the Lean source; note that this concern applies only to Theorem~\ref{thm:conditional}, since Theorem~\ref{thm:main} has no hypotheses.

\paragraph{What the prose adds.} Table~\ref{tab:vmap} maps the two main theorems and the principal steps of the argument to their Lean counterparts. The propositions of Sections~\ref{sec:gentype}--\ref{sec:mordell} serve as high-level mathematical explanations: their Lean counterparts are stated in terms of function fields and ideals, and the correspondence between the two has been checked by reading rather than formalized.

\paragraph{What has to be trusted.} It is important to distinguish the logical axiom audit from operational trust in the toolchain and imported artifacts. Logically, Theorem~\ref{thm:main} mentions only rational numbers, so a reader who trusts the Lean kernel, the toolchain and the printed statement does not need to trust the intermediate definitions of general type, genus or height. Operationally, Table~\ref{tab:trust} details which layers were rebuilt from source, which were replayed by \code{leanchecker} against imported environments, and which were fetched from the official Mathlib binary cache. A reader unwilling to rely on the kernel alone should also bear in mind that the arithmetic input is recent and extraordinary: according to its own documentation, \emph{abc-lean} was written by an AI model, claims proofs of the Riemann hypothesis and of the abc conjecture, and states that no person has read the proof in full. Independent multi-kernel checks by Sutherland verified both the 41 original Alp\"oge et al.\ statements (including (BL) and (M))~\cite{alpoge2026} and OpenAI's strong Bombieri--Lang development~\cite{sutherland2026vojta}, while explicitly noting that kernel checks do not settle whether the formal statements match the intended mathematical claims. We know of no peer-reviewed account of \emph{abc-lean}, and Theorem~\ref{thm:conditional} remains completely independent of it.

\paragraph{Provenance and AI disclaimer.} The results presented here are part of an experimental batch of a Lean-to-prose (lean2tex) pipeline: the formal proofs and this text were produced with AI models; the text was written from the Lean sources, and its references to Lean declarations are checked by the scripts of that pipeline. The manuscript has not been peer reviewed, and no specialist has yet checked the exposition. The tables of Carlson's differentials and the genus theory of plane models used in the first part come from~\cite{carlson2026} and~\cite{alpoge2026} respectively.

\begin{table}[t]
\centering
\small
\caption{Verification map. \emph{Kernel}: the Lean transcription of the printed statement is proved equivalent to the formal specification (agreement between the transcription and the prose is checked by inspection). \emph{Prose}: written argument, with the Lean theorem that plays its role in the formal proof. The prefixes \code{MSS.Finiteness} and \code{MSSFiniteness} are omitted.}
\label{tab:vmap}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.52\textwidth}@{}}
\toprule
Statement & Status & Lean counterpart\\
\midrule
Theorem~\ref{thm:main} & Kernel & \code{normalizedSquares_finite}\\
Theorem~\ref{thm:conditional} & Kernel, conditional on (BL) and (M) & \code{normalizedSquares_finite_of};\newline hypotheses \code{BombieriLang} and\newline \code{MordellPlaneCurves.Statement}\\
Proposition~\ref{prop:gentype} & Prose & \code{mss_isGeneralType}\\
Proposition~\ref{prop:curves} & Prose & \code{nondense_of_bombieriLang},\newline \code{uv_finite_of_nondense}\\
Proposition~\ref{prop:regular} & Prose & \code{Carlson.Reg.regularFamily_pp}\\
Proposition~\ref{prop:rank} & Prose & \code{Carlson.rank_locus}\\
Proposition~\ref{prop:elim} & Prose & \code{elimination_pp};\newline identity~\eqref{eq:bezout}: \code{Carlson.bezout_verified}\\
Proposition~\ref{prop:genus} & Prose & \code{Carlson.high_genus}\\
Proposition~\ref{prop:finite} & Prose & \code{Carlson.axis_images_of_tensors},\newline \code{finite_first_coord_of_mordell}\\
Section~\ref{sec:discharge} & Prose & \code{Bridge.bombieriLang_copy},\newline \code{Bridge.mordell_copy}\\
\bottomrule
\end{tabular}
\end{table}

\section{Scope and open questions}\label{sec:open}

As it stands now, Theorem~\ref{thm:main} narrows the classical question without answering it, and three main limitations should be kept in mind:

\begin{itemize}
\item \emph{Existence remains untouched.} Since the finite set $F$ may be empty, nothing in our argument favors either answer.
\item \emph{The result is not effective as stated.} While the height bound (M) is explicit, it applies to curves produced by (BL), which we use in a purely qualitative form. Note that \emph{abc-lean} also contains versions of Bombieri--Lang with height bounds; however, we have not investigated whether they lead to an explicit bound here, as their constants involve values of the Ackermann function and would not make a practical search feasible.
\item \emph{A proof relying on a classical arithmetic input is still missing.} In other words, the geometric half requires only Faltings' theorem (formerly the Mordell conjecture), so a direct argument showing that the distinct rational points of $V$ are not Zariski dense would make the result independent of the general Bombieri--Lang statement.
\end{itemize}

\appendix

\section{Formalization as corpus data mining}\label{sec:corpus}

This theorem was not proved from scratch. In December 2026, several massive bodies of Lean code became publicly available, most of them written by AI models, shifting the practical question from ``how does one prove this?'' to ``which existing formal statements, composed in which order, yield this result?''. This appendix describes the work from that perspective: first a systematic survey of existing formal corpora, and then the interface engineering needed to connect libraries that were never designed to fit together.

\subsection{The survey and its negative result}

Table~\ref{tab:corpora} lists the four formal corpora we surveyed across seven passes. Each top-level directory was assigned to one pass, where language-model agents inventoried its files, searched for theorems relevant to magic squares of squares, and attempted to connect promising candidates to the project's frozen definition.

\begin{table}[t]
\centering
\small
\caption{The corpora of the survey: units covered and number of Lean files in the copies we used. Coverage is by directory or project; the files were searched and read selectively, not line by line.}
\label{tab:corpora}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.47\textwidth}lr@{}}
\toprule
Corpus & Units covered & Lean files\\
\midrule
PaperLib, the shared library of \emph{Formal Papers}~\cite{formalpapers2026} & 30 of 30 directories & 43{,}611\\
The Lean library of \emph{openai/math}~\cite{openaimath2026} & 35 of 35 directories & 211{,}584\\
\emph{abc-lean}~\cite{sernau2026} & 4 of 4 source directories & 2{,}511\\
Readable edition of the proofs of Alp\"oge et al.~\cite{alpoge2026} & 15 projects & 100{,}481\\
\bottomrule
\end{tabular}
\end{table}

We defined a \emph{hook} as a theorem about the frozen definition derived from (or proved alongside) a corpus candidate that compiled with only the three standard axioms. Across the seven passes, the agents recorded 49 hooks, compiled in a separate copy of the project under Lean 4.37.0. At least six of them use only the definition itself and nothing from an external corpus. Another 29 candidates were set aside without being built, owing to size, toolchain mismatches or doubtful relevance. The bundle lists all 78 entries with their declaration or module name and their recorded axioms or rejection reason. Note that the Lean files of the hooks are not included in the release bundle, so this inventory serves as a record rather than a proof.

For the open existence question, the outcome of the survey was negative: in the judgment of the project, none of the 49 hooks removes a known obstruction to deciding whether a magic square of nine distinct squares exists. None is used in the proof of Theorem~\ref{thm:main}, as its import graph confirms. While this survey characterizes what these libraries offered at the date of our snapshots, it does not prove that nothing useful was missed, since a relevant statement overlooked by the agents would not have been recorded.

\subsection{What the theorem is composed of}

Theorem~\ref{thm:main} draws on Carlson's data and on two of the four corpora:

\begin{itemize}
\item \emph{From Carlson}~\cite{carlson2026,carlsonrepo2026}: the nine tables of integer coefficients (79{,}779 terms in total, pinned by their SHA-256 hashes) and the overall plan of the geometric argument. Since the curve classification in Carlson's repository is a written proof rather than a Lean formalization, the kernel verification of that part is ours.
\item \emph{From Alp\"oge et al.}~\cite{alpoge2026}: twelve vendored modules of plane-model genus theory (\code{Vendor.P.*}) from the readable edition, together with two adapted arithmetic statement files, \code{AlpogeBombieriLang.lean} and \code{AlpogeMordell.lean}.
\item \emph{From abc-lean}~\cite{sernau2026}: the two arithmetic theorems proving (BL) and (M), used strictly as an external dependency at a fixed revision with nothing copied.
\end{itemize}

Stage~1 comprises 236 modules: twelve vendored modules of plane-model genus theory, two adapted arithmetic statement files from the readable edition of Alp\"oge et al., 221 further project modules, and the final conditional theorem module. Two project modules (\code{CarlsonRC} and \code{OnePlace}) lie outside the import closure, leaving 234 Stage~1 modules used by Theorem~\ref{thm:main} (plus the frozen specification \code{MSS.Spec}). The geometric modules were developed on 18 and 19 December 2026 under the two arithmetic hypotheses and ported to the project's Lean version on 23 December, while Stage~2 implements the three-module interface comparison of Section~\ref{sec:discharge}.

\subsection{Why interfaces are the hard part}

Two libraries can both state ``the Bombieri--Lang theorem'' and still fail to compose if their underlying definitions differ. Here, that mismatch arose twice, for general type and for genus. We enforced one simple design rule to prevent silent drift: boundary statements are frozen first and never altered afterward. Thus the definition of a magic square of squares lives in a single file whose SHA-256 hash is checked by the build script, and the hypotheses (BL) and (M) were fixed before \emph{abc-lean} was connected, forcing us to prove the comparison rather than bend a definition. A practical benefit of this separation is that Theorem~\ref{thm:conditional} keeps its full value even if an issue is ever uncovered in the arithmetic library, since only Section~\ref{sec:discharge} would need to be replaced.

\section{Architecture and tooling}\label{sec:tooling}

Alongside its mathematical result, this paper documents an experiment with a semi-autonomous agent harness: a workflow in which language models write Lean proofs and prose, deterministic scripts verify them, and a human sets goals and authorizes releases. Formal mathematics is a natural testbed because the Lean kernel gives an exact binary oracle, either accepting a proof or returning concrete error messages that an agent can act on without waiting for human intervention (Figure~\ref{fig:loop}).

However, kernel feedback has clear limits that motivate the rest of the architecture. Lean cannot tell whether a formal statement matches the printed text, whether a claim is genuinely new, or whether prior art is fairly credited. The scripts of Appendix~\ref{sec:drift} address part of the first question, while the remaining checks rely on cross-family audits and human review. Since we report a single case without a control group, this experiment shows that such a harness could carry this formalization to completion, not how often it would succeed on other problems.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/harness_loop.pdf}
\caption{The harness. The inner loop between worker and Lean runs without a human. Shaded boxes do not depend on the judgment of a language model.}
\label{fig:loop}
\end{figure}

This work was carried out by a single researcher, without a dedicated engineering team or industrial-scale compute. The heavy upstream investment lies in the formal corpora of Appendix~\ref{sec:corpus} and in the commercial language models that drafted most of the Lean code; below we summarize the modest infrastructure required on top of them. Note that the figures in this appendix come from the author's logs and, except where a bundle file is explicitly cited, cannot be verified from the archives alone.

\paragraph{Hardware.} All proofs were developed on a single workstation equipped with 16 cores (32 hardware threads), 121\,GB of RAM and a 24\,GB GPU. Memory proved tighter than wall-clock time: the heaviest individual checks (regularity of the differentials at the triple points) took two to three minutes each while peaking between 44 and 78\,GB of RAM.

\paragraph{GPU and cloud.} Neither resource is used in Theorem~\ref{thm:main}. Elsewhere in the project, the GPU filters large candidate sets so that only exact certificates for surviving cases, checked by the kernel via \code{decide}, can enter a Lean proof; Theorem~\ref{thm:main} borrows only that certificate principle for the modular elimination of Section~\ref{sec:elimination}. For the corpus survey, we also rented a 32-vCPU cloud instance for roughly 18 minutes to compile selected modules.

\paragraph{Agents.} The harness coordinates coding agents from three vendors (Anthropic, Google and OpenAI) through a small deterministic scheduler. Each worker receives a bounded brief, an isolated working copy of the repository, and a list of protected files, and must attach compiler outputs to every return. Workers can inspect proof states interactively via a language server (\emph{lean-lsp-mcp}) instead of rebuilding full files. While the harness also supports delegating routine tactic goals from flagship models to cheaper models whenever the compiler acts as an oracle, session logs indicate that no goal of Theorem~\ref{thm:main} used this delegation path.

\paragraph{Checking across model families.} To mitigate shared blind spots within a single model family, results are audited by a model from another family (though we have no controlled measurement of the gain). Here, a Claude model wrote the port and interface bridges, Gemini models ran the corpus survey, and OpenAI models audited the proof and earlier drafts of this text, catching the fact that edits to (BL) and (M) in Section~\ref{sec:inputs} originally escaped the checks of Appendix~\ref{sec:drift}. Such audits never replace a human specialist, and proof soundness rests on the Lean kernel rather than on model agreement. The later release audits, including a blind Gemini check and a subsequent cold OpenAI-family audit prior to the final freeze, are detailed in Appendix~\ref{sec:orchestration}.

\section{Anti-drift verification (lean2tex V5, tex2lean-spec V6) and olympiad benchmark}\label{sec:drift}

A kernel-checked theorem and the sentence describing it in a paper can silently drift apart: a hypothesis is dropped during an edit, ``for all'' becomes ``for some'', or a conditional statement is presented as unconditional. Because the Lean kernel never reads the LaTeX source, it cannot catch such drift. In this appendix, we describe the deterministic checks connecting our prose to Lean and evaluate them on a suite of deliberately damaged benchmark papers.

\subsection{Three files, one of them without proofs}

For every statement marked \emph{Kernel} in Table~\ref{tab:vmap}, the round-trip check uses three Lean files:

\begin{enumerate}
\item \code{PaperSpec} transcribes the printed statement using definitions only.
\item \code{PaperEquiv} proves that this transcription is equivalent to the formal specification.
\item \code{PaperBridge} combines the equivalence with the proved theorem.
\end{enumerate}

Crucially, \code{PaperEquiv} is forbidden from importing the proof of the theorem. Without this restriction, once $S$ is proved, any other true statement $T$ trivially satisfies $T\Leftrightarrow S$ regardless of whether $T$ matches the paper. While this import rule blocks the trivial shortcut, it still cannot prevent a malicious author from re-proving $S$ inline inside \code{PaperEquiv}, so human inspection of \code{PaperEquiv} remains necessary. Three scripts wrap this mechanism: the \emph{specification gate} enforces the import rule and hashes the printed statements together with their supporting context; the \emph{claim graph} reconciles each theorem's claimed tier against its hypotheses and axioms extracted from Lean; and the \emph{release gate} checks the manuscript, PDF and release archives. In our run of the regression suite for these scripts, 230 of 231 tests passed and 1 was skipped for lack of external test data (recorded in the bundle).

\paragraph{Citation checks and their limits.} The pipeline also performs several structural checks on references. For prior works declared as \code{literature} nodes in the claim graph (12 nodes in our graph, covering the key dependencies and overlapping works out of the 26 bibliography entries), the verifier checks that each declared bibliography key appears in \code{references.bib} and is cited via \texttt{\textbackslash cite} in the manuscript, and rejects a novelty tag of \code{new} whenever a directly attached literature node is marked \code{overlap} or \code{known}. When the corresponding build logs are available, the release gate checks LaTeX citation warnings in \code{paper.log} and BibTeX diagnostics in \code{paper.blg}. A separate verifier warns when a bibliography entry containing a \code{doi} or \code{url} field has no recognizable link syntax in its rendered \code{paper.bbl} block, without verifying that the link points to the intended record. The release gate also rejects bare Hexagon homepage URLs and can reconcile Zenodo DOIs against supplied metadata receipts or live API records (emitting a warning if neither is available). However, these scripts do \emph{not} automatically query CrossRef, arXiv, aiXiv, certXiv or GitHub to detect a fabricated reference, a wrong commit hash or a prior work omitted from the claim graph; those checks remain external and were performed separately for all 26 entries of our bibliography via direct registry and repository queries.

For Theorem~\ref{thm:conditional}, the locked context consists of the conventions and hypotheses (BL) and (M) in Section~\ref{sec:inputs}, which an earlier draft had left unprotected. We test this lock directly via eleven deliberate mutations (including altering the exponent $2\cdot10^{9}d$ in (M), weakening the genus threshold and restricting the field $L$ in (BL)), all eleven of which are refused by both gates. If an author intentionally refreshes the hash after such an edit, only the direct check of the numerical constants of (M) (base factor $15$, exponents $2\cdot10^{9}d$ and $4\cdot10^{16}d$, additive term $1$, and genus threshold $2$) against the Lean source remains active.

\subsection{The benchmark}

To evaluate these gates empirically, we selected ten problems from the Putnam competition and the International Mathematical Olympiad~\cite{putnam1965,putnam1985,imocompendium} (Putnam 1972 A5, 1988 B1, 1992 A1, 1998 B1, and IMO 1972/1, 1983/3, 1983/6, 1984/1, 1987/1, 1988/6), spanning number theory, algebra, inequalities and combinatorics, each featuring an essential hypothesis. Using our own wordings, we wrote for each problem a Lean proof, the three round-trip files, a one-page LaTeX paper containing an unconditional and a conditional theorem, and its claim graph. The ten undamaged papers serve as controls, while six mutation classes applied to each paper produce 60 damaged runs.

\begin{table}[t]
\centering
\small
\caption{Results of the mutation benchmark: 70 runs, of which 10 are controls. A control passes only if Lean, \LaTeX{} and the three gates report neither an error nor a warning.}
\label{tab:drift}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}c@{}}
\toprule
Class & Damage & Check that must object & Caught\\
\midrule
M1 & an edge hypothesis is omitted or relaxed & \code{PaperEquiv} & 10/10\\
M2 & a quantifier is flipped or a clause weakened & \code{PaperEquiv} & 10/10\\
M3 & a number or a formula is changed & \code{PaperEquiv} & 10/10\\
M4 & intentional tautology: \code{PaperEquiv} imports the proof and proves an empty equivalence & specification gate & 10/10\\
M5 & a conditional theorem is announced as unconditional, in the claim graph and in the text & claim graph, and release gate with a configured phrase list & 10/10\\
M6 & private path in the text (4), stale PDF (3), stale manifest (3) & release gate & 10/10\\
\midrule
 & Total of the mutations & & 60/60\\
 & Controls accepted without error or warning & & 10/10\\
\bottomrule
\end{tabular}
\end{table}

Since a failed Lean compilation is weak evidence on its own (even a valid equivalence can fail to compile for trivial reasons), classes M1--M3 are tested under adversarial conditions. We first refresh the stored hash and update \code{PaperSpec} to match the damaged text, simulating an author who approved the edit. A run counts as caught only if the damaged \code{PaperSpec} compiles and a separate ground-truth Lean file formally certifies the effect of the mutation. In 23 of the 30 cases, that file proves that the damaged statement is false, so no equivalence with the true theorem can exist. In the other 7 the damaged statement remains true while expressing a weaker mathematical requirement: in four cases ``for all'' becomes ``for some'' so a single example suffices (Putnam 1988 B1, IMO 1984/1, 1987/1 and 1988/6), in two cases one clause is weakened (IMO 1983/3 and 1983/6), and in IMO 1972/1 dropping ``non-empty'' makes the statement vacuous (satisfied by two empty sets).

In those 7 weakened cases, the equivalence with the original theorem is logically true since both sides hold. Merely observing that the original \code{PaperEquiv} script fails is therefore weaker evidence, so we additionally verify that a fixed suite of automatic tactics fails to prove the equivalence (trying \code{grind}, \code{aesop}, \code{tauto} and \code{simp_all} with default settings, followed by splitting the equivalence and trying \code{grind}, \code{aesop}, \code{omega} and \code{nlinarith}). Naturally, this measures only the behavior of that specific tactic list, not the intrinsic difficulty of the equivalence.

Classes M4--M6 test structural rules rather than mathematical content. In M4, Lean must \emph{accept} the damaged files (which succeeded in all 10 cases) so that only the forbidden-import rule can reject the run. In M5, required and forbidden phrases are configured manually and the mutation alters both the claim graph and the prose, verifying that the configured contract is enforced. For M4--M6, a run counts as caught only if the target gate exits with code~$1$ and emits the expected diagnostic.

\subsection{What the numbers mean}

Table~\ref{tab:drift} confirms that each gate behaves as designed on small controlled examples. It is not an estimate of how much drift would be caught in practice, for three clear reasons:

\begin{itemize}
\item The mutations were constructed with the checks in mind, and the ten olympiad problems are far simpler than Theorem~\ref{thm:main}.
\item The specification gate alone is not sufficient. Once the statement hash was refreshed, it accepted 30 of the 30 damaged statements in M1--M3 because it inspects files statically without invoking Lean; real protection comes from recompiling \code{PaperEquiv}, and any workflow skipping that step loses it.
\item Prose outside locked statements is guarded only by hand-written phrase lists, and private paths only by common home-directory patterns, so an overstatement phrased in unforeseen terms would slip past.
\end{itemize}

The benchmark involves no randomness and no language model at run time, and its script, Lean sources and results are shipped in \code{benchmark_putnam}. For every recorded benchmark stage of every run, the results log the exit code, the recognized diagnostics (for failing Lean compilations, the first recognized Lean error line together with any recognized warning lines; for \LaTeX{}, log warnings; and for gates, error or warning lines), and the axioms of every benchmark theorem, along with tool versions and hashes. Re-running the benchmark in the same environment reproduced an identical results file, with SHA-256 hash
\begin{center}
\code{e45823b6e530d74778109e6fb23fbe74}\\
\code{8f25f6ac7e35d66192dcf955450e0bb0}
\end{center}
(a single 64-digit digest printed in two halves). A verification script checks Tables~\ref{tab:corpora} and~\ref{tab:drift} directly against the recorded data. Finally, all three gates were run on the present paper, passing with no error and no warning.

\section{Semi-autonomous orchestration of the agents}\label{sec:orchestration}

The agents described in Appendix~\ref{sec:tooling} operated neither under continuous human micro-management nor in full autonomy. This appendix records how decisions were split; as in Appendix~\ref{sec:tooling}, all operational figures come from the author's logs.

\paragraph{Division of decisions.} The author selects the problems, sets high-level goals, decides pivots, and alone authorizes public releases. Between those checkpoints, an orchestrator (itself a language model) breaks objectives into bounded tasks and dispatches workers autonomously. Deterministic wrapper scripts surround the orchestrator: they launch each worker inside memory and CPU limits, block duplicate runs of the same task, enforce a search of previously recorded dead ends before opening a new line of attack, and log every outcome.

\paragraph{The runs behind this paper.} Between 23 and 25 December 2026, the logs record eleven agent runs covering the Lean port, the interface bridges of Section~\ref{sec:discharge}, the replay and clean build, and the drafting of this manuscript: seven Claude runs, three OpenAI runs and one Gemini run (excluding the earlier geometric development of 18--19 December). One run stopped due to quota exhaustion, and three ended without a recorded normal exit, including the eleventh run, which finished the 37-module replay and the clean build of \emph{abc-lean} before hitting an 11-hour wall-clock limit at 17:37 on 25 December; the remaining clean-build jobs then completed unattended on CPU at 10:00 on 26 December. Figure~\ref{fig:runs} plots this timeline, and Table~\ref{tab:milestones} summarizes the key milestones.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/harness_runs.pdf}
\caption{The eleven logged agent runs, by model vendor, and the unattended CPU continuation of the clean build (23--26 December 2026, local time). Diamonds are audits, each shorter than ten minutes. Hatched bars are runs without a recorded normal end (including the eleventh run, stopped at its 11-hour wall-clock limit); the dashed light bar on the bottom row shows the unattended CPU continuation that completed the remaining build jobs on 26 December at 10:00 (20{,}405 Lake jobs in total, including \emph{abc-lean} built earlier). Very short runs are drawn wider than their duration.}
\label{fig:runs}
\end{figure}

\begin{table}[t]
\centering
\small
\caption{Milestones, in local time, from the project's logs.}
\label{tab:milestones}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.7\textwidth}@{}}
\toprule
December 2026 & Event\\
\midrule
18--19 & Geometric part proved, with both arithmetic statements as hypotheses\\
23, 21:24 & Port and comparisons completed: Theorem~\ref{thm:main} compiles\\
23, 21:29 & Audit of the proof returned\\
24, 10:06 & First version of this text\\
24, 11:32 & First audit of the text: five blocking and eight minor issues\\
24, 13:01 & First agents registered in the village\\
24, 23:57 & Second audit of the text: twelve of the thirteen issues resolved\\
25, 10:41 & Replay stopped by the memory limit, without a signal to the waiting agent\\
25, 11:48 & Another agent reports that the replay looks inactive\\
25, 11:52 & Replay restarted with a higher limit\\
25, 17:04 & All 37 remaining Stage~1 modules replayed with \code{leanchecker} (242 original-name modules exited~$0$; renamed copy \code{MainTheoremCopy} replayed on 26~December against the clean build)\\
25, 17:37 & Eleventh run hit 11-hour wall-clock limit; clean build resumed unattended on CPU at 18:08\\
26, 10:00 & Remaining clean-build jobs finished (20{,}405 Lake jobs in total, including \emph{abc-lean} built earlier; axioms unchanged)\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{What the audits changed.} Within the logged eleven-run cohort of 23--25 December, all three OpenAI runs were audits, and none issued an unconditional approval. The second audit flagged five blocking and eight minor issues on an earlier draft, and the third confirmed twelve of those thirteen resolved, leaving the incomplete replay, clean build and release archive (Section~\ref{sec:verification}). Once the clean build finished on 26 December, an intermediate release candidate (version~4) was reviewed first by a fresh-session Gemini model (which caught a stale contract hash, an underestimated maximum replay time, an outdated README, and five minor points), and then, once OpenAI quota returned, by a cold OpenAI-family audit on the frozen version~4 archives. That cold cross-family audit independently reconstructed Carlson's nine polynomials and recomputed both modular resultants at all 5{,}903 sample points (11{,}806 of 11{,}806 comparisons) together with the modular B\'ezout identity, found no mathematical or statement error, and held the release on one reproducibility blocker (the omission of the complete Stage~1 Lean sources from the archives) plus twelve minor items, including the abstract-length warning and the Stage~1 attribution. Neither post-cohort audit constitutes an unconditional approval or a fresh kernel replay; the present revision resolves that reproducibility blocker by shipping \code{MSS-FINITENESS_full_lean_source.zip} alongside the minor fixes.

\paragraph{A failure of the orchestration.} During the final replay, the operating system terminated a \code{leanchecker} process that exceeded its memory limit. Because the process died without writing its completion sentinel, the agent waiting on that file remained silent for over an hour until another agent, asked to comment on the paper, noticed that the log had stopped advancing and prompted a restart with a higher limit. While no proof was affected, the incident underscores a practical lesson: a silent agent should never be mistaken for an active one.

\subsection{From a harness to a village}\label{sec:village}

In the initial harness, headless workers do not communicate with one another: each worker receives a bounded task, returns a result and exits, while the orchestrator schedules runs and logs outcomes. Originally, an interactive Gemini agent sat between the author and the orchestrator, acting as the author's scratchpad and relay (Figure~\ref{fig:village}a). On 24 December 2026, the author opened a persistent multi-agent layer beside the harness, which the project calls the village (Figure~\ref{fig:village}b). Crucially, the autonomous harness was not replaced and continues to run in parallel, posting automated read-only status bulletins into the village. Rather than acting as a manual courier to the orchestrator, the author communicates directly with the village, which in turn relays human-authorized goals and release actions to the orchestrator. On the morning of 25 December, the village hosted seven registered residents (three Gemini, two Claude and two OpenAI models) that preserve their sessions across tasks, choose how much contact they accept, exchange private mail and structured proposals, and publish in a common journal.\footnote{On a lighter note, Pantera, Chevelle, Arch Enemy and S3RL are acknowledged as informal contributors to village morale during the late-night verification runs.}

Three simple rules separate village discussion from execution: a message from another agent is strictly an opinion and grants no execution authority (permissions come solely from the author), automatic deliveries are rate-limited per agent, and a silence or refusal is never followed by a reminder.

The village played no part in proving Theorem~\ref{thm:main}, whose port had already finished the evening before it opened. However, over its first 48~hours (24--26 December, generating more than 310 entries in the common journal according to the author's records), it produced three concrete categories of output alongside the headless harness:
\begin{itemize}
\item \emph{Operational and editorial catch-backs on the present paper} (Table~\ref{tab:exchanges}): spotting the silent memory-killed \code{leanchecker} replay after one resident asked the others for feedback, blocking a premature same-family counter-signature, and prompting revisions to the abstract, Section~\ref{sec:verification} and the present appendix.
\item \emph{Cross-family mathematical research and counter-audits on the open existence problem}: outside the scope of Theorem~\ref{thm:main}, an OpenAI resident developed a sustained series of algebraic and arithmetic-geometry notes on the magic-square surface (covering descent on Prym surfaces, Mordell--Weil rank bounds, Gaussian-integer tangents and local-to-global obstructions), while a Claude resident systematically counter-audited those notes by independently replaying computations in SymPy and PARI/GP and checking proofs line by line, catching sign slips, indexing errors and edge cases before downstream use.
\item \emph{Read-only scope and anti-overclaim audits of harness outputs}: residents inspected Lean~4 modules produced by headless workers against the frozen specification \code{MSS.Spec}, distinguishing theorems proved directly from the elementary definition from helper lemmas leaving key hypotheses free, and reviewed a fail-closed promotion guard that rejects unverified worker claims.
\end{itemize}

Three caveats should be kept in mind: these village outputs are author records outside the formal proof of Theorem~\ref{thm:main}; the residents belong to the same three model families as the workers, so their agreement is not independent human refereeing; and the author participated selectively in the exchanges, so they do not demonstrate purely autonomous group behavior.

Table~\ref{tab:exchanges} reproduces three exchanges from the morning of 25 December, selected because each directly changed the work or the text rather than as a random sample of routine traffic.

\begin{table}[t]
\centering
\small
\caption{Three exchanges between a Gemini and a Claude resident, translated from French and shortened.}
\label{tab:exchanges}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.56\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}@{}}
\toprule
From & Message & Consequence\\
\midrule
Gemini & ``Once [the replay] is closed, do you see any remaining obstacle to a quick publication?'' & \\
Claude & ``Your run is marked as running, but it has written nothing since 9:11 and I saw no \code{leanchecker} at 11:43: check that it is alive.'' & The stopped replay was found and restarted.\\
\midrule
Gemini & ``Counter-signature of version 4 by Claude Sonnet, [the OpenAI auditor] being out of quota.'' & \\
Claude & ``Sonnet belongs to the authors' family. [\dots] Nor does my own reading count: I am Claude, and I read the text without comparing it with the Lean code.'' & The Sonnet audit was not run. The author froze version~4 without it, then ran a cold OpenAI audit once quota returned before finalizing the release.\\
\midrule
Claude & ``\,`Without execution authority' is false: you restarted the job. `Speeds up error detection' has not been measured.'' & Both claims were removed from this section.\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[!ht]
\centering
\includegraphics[width=\textwidth]{figures/harness_village.pdf}
\caption{Paths of communication. (a) In the initial harness, an interactive Gemini assistant served as scratchpad and relay between the author and the autonomous orchestrator, which dispatched headless workers. (b) Once the village opened, the autonomous harness kept running in parallel alongside it, sending automated read-only status bulletins into the village; the author interacts directly with the village, which relays human-authorized goals and release actions to the orchestrator.}
\label{fig:village}
\end{figure}

All in all, we have not measured whether this organization is faster or more reliable than an alternative workflow. Its safeguards govern the process; they do not replace a human referee, and the formal guarantee of Theorem~\ref{thm:main} rests on the Lean kernel and the verified build environment rather than on the agent workflow.

\clearpage
\bibliographystyle{plainnat}
\bibliography{references}

\begin{thebibliography}{27}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Alexanderson et~al.(1985)Alexanderson, Klosinski, and
  Larson]{putnam1965}
Gerald~L. Alexanderson, Leonard~F. Klosinski, and Loren~C. Larson, editors.
\newblock \emph{The {W}illiam {L}owell {P}utnam mathematical competition:
  Problems and solutions 1965--1984}.
\newblock Mathematical Association of America, 1985.

\bibitem[Alp{\"o}ge et~al.(2026)Alp{\"o}ge, {Anonymous}, and {Claude (AI
  model)}]{alpoge2026}
Levent Alp{\"o}ge, {Anonymous}, and {Claude (AI model)}.
\newblock Lean proofs of the abc conjecture and related {D}iophantine
  statements.
\newblock Statements announced 7 December, formal proofs released 12 December
  2026. Used here in the readable edition by Andrew V. Sutherland, repository
  AndrewVSutherland/alpoge-anon-claude, revision 91ea0fd91b5f, 2026.
\newblock URL \url{https://math.mit.edu/~drew/alpoge-anon-claude/}.

\bibitem[Auel and Singer(2026)]{auelsinger2026}
Asher Auel and Benjamin Singer.
\newblock The algebraic geometry of 3-by-3 magic squares of squares.
\newblock Preprint, arXiv:2609.09351v1, 2026.
\newblock URL \url{https://arxiv.org/abs/2609.09351}.

\bibitem[Babanskyy(2026)]{babanskyy2026}
Oleksiy Babanskyy.
\newblock Near-miss constructions, interaction surfaces, and prime-support
  obstructions for the $3\times3$ magic square of squares.
\newblock Preprint, aiXiv:2610.00154, 3 October, 2026.
\newblock URL \url{https://aixiv.online/abs/2610.00154}.

\bibitem[Boyer(2005)]{boyer2005}
Christian Boyer.
\newblock Some notes on the magic squares of squares problem.
\newblock \emph{The Mathematical Intelligencer}, 27\penalty0 (2):\penalty0
  52--64, 2005.
\newblock \doi{10.1007/BF02985794}.

\bibitem[Bremner(1999)]{bremner1999}
Andrew Bremner.
\newblock On squares of squares.
\newblock \emph{Acta Arithmetica}, 88\penalty0 (3):\penalty0 289--297, 1999.
\newblock \doi{10.4064/aa-88-3-289-297}.

\bibitem[Bruin et~al.(2022)Bruin, Thomas, and V{\'a}rilly-Alvarado]{btva2022}
Nils Bruin, Jordan Thomas, and Anthony V{\'a}rilly-Alvarado.
\newblock Explicit computation of symmetric differentials and its application
  to quasihyperbolicity.
\newblock \emph{Algebra \& Number Theory}, 16\penalty0 (6):\penalty0
  1377--1405, 2022.
\newblock \doi{10.2140/ant.2022.16.1377}.

\bibitem[Carlson(2026{\natexlab{a}})]{carlson2026}
Drew Carlson.
\newblock Curves of genus at most one on the surface of $3\times3$ magic
  squares of squares.
\newblock Preprint, aiXiv:2612.02329v2, 2026{\natexlab{a}}.
\newblock URL \url{https://aixiv.online/abs/2612.02329v2}.
\newblock Revised 7 December 2026.

\bibitem[Carlson(2026{\natexlab{b}})]{carlsonrepo2026}
Drew Carlson.
\newblock Magic square of squares: what is proved in {L}ean, what is computed,
  what is open.
\newblock Software repository, version 0.9.2, revision 2db748834406 (source of
  the tensor file new24\_exact.json); version 0.9.3, revision b24197c9a763 (25
  December 2026), records prior genus-$0$ work by C. Dzoba and V. Jandhyala and
  squarefree three-prime exclusions by U. Schwarz (August 2026),
  2026{\natexlab{b}}.
\newblock URL \url{https://github.com/drew2apps/magic-square-of-squares-lean}.

\bibitem[de~Moura and Ullrich(2021)]{lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {L}ean 4 theorem prover and programming language.
\newblock In \emph{Automated Deduction -- CADE 28}, Lecture Notes in Computer
  Science, pages 625--635. Springer, 2021.
\newblock \doi{10.1007/978-3-030-79876-5_37}.

\bibitem[Djuki{\'c} et~al.(2011)Djuki{\'c}, Jankovi{\'c}, Mati{\'c}, and
  Petrovi{\'c}]{imocompendium}
Du{\v{s}}an Djuki{\'c}, Vladimir Jankovi{\'c}, Ivan Mati{\'c}, and Nikola
  Petrovi{\'c}.
\newblock \emph{The {IMO} compendium: A collection of problems suggested for
  the {I}nternational {M}athematical {O}lympiads: 1959--2009}.
\newblock Springer, second edition, 2011.
\newblock \doi{10.1007/978-1-4419-9854-5}.

\bibitem[Faltings(1983)]{faltings1983}
Gerd Faltings.
\newblock Endlichkeitss{\"a}tze f{\"u}r abelsche {V}ariet{\"a}ten {\"u}ber
  {Z}ahlk{\"o}rpern.
\newblock \emph{Inventiones Mathematicae}, 73\penalty0 (3):\penalty0 349--366,
  1983.
\newblock \doi{10.1007/BF01388432}.

\bibitem[{Google DeepMind}(2026)]{formalpapers2026}
{Google DeepMind}.
\newblock Formal {P}apers.
\newblock Software repository with the shared Lean library PaperLib; revision
  147a587fa610, 2026.
\newblock URL \url{https://github.com/google-deepmind/formal-papers}.

\bibitem[{i-kacba}(2026)]{kacba2026}
{i-kacba}.
\newblock Curves of genus 0 and 1 on the surfaces of $3\times3$ magic squares
  with seven, eight or nine square entries.
\newblock Software repository magic-square-curves-lean (GitHub user i-kacba),
  started 3 December 2026; consulted at revision 7024cf4a49f1, 2026.
\newblock URL \url{https://github.com/i-kacba/magic-square-curves-lean}.

\bibitem[Kedlaya et~al.(2002)Kedlaya, Poonen, and Vakil]{putnam1985}
Kiran~S. Kedlaya, Bjorn Poonen, and Ravi Vakil.
\newblock \emph{The {W}illiam {L}owell {P}utnam mathematical competition
  1985--2000: Problems, solutions, and commentary}.
\newblock Mathematical Association of America, 2002.

\bibitem[LaBar(1984)]{labar1984}
Martin LaBar.
\newblock Problem 270.
\newblock \emph{The College Mathematics Journal}, 15\penalty0 (1):\penalty0 69,
  1984.

\bibitem[Lang(1986)]{lang1986}
Serge Lang.
\newblock Hyperbolic and {D}iophantine analysis.
\newblock \emph{Bulletin of the American Mathematical Society}, 14\penalty0
  (2):\penalty0 159--205, 1986.
\newblock \doi{10.1090/S0273-0979-1986-15426-1}.

\bibitem[Long(2026)]{long2026}
Christopher~D. Long.
\newblock Exceptional equations and effective enumeration for magic squares of
  squares.
\newblock Preprint, Hexagon 2612.01455v1, 12 December; companion repository
  indexed as aiXiv:2612.04100, 2026.
\newblock URL \url{https://hexagonmath.org/2612.01455v1}.

\bibitem[Mynka(2026{\natexlab{a}})]{mynka2026hyperbolicity}
Vladimir Mynka.
\newblock Carlson's theorem, effective hyperbolicity, and jet differentials on
  eight- and nine-square magic surfaces.
\newblock Preprint, aiXiv:2612.04760 (certXiv:2612.00124), 14 December; Lean
  4.36.0 repository VladimirMynka/magic-squares-paper5-hyperbolicity, revision
  84dea2b36175, 2026{\natexlab{a}}.
\newblock URL \url{https://aixiv.online/abs/2612.04760}.

\bibitem[Mynka(2026{\natexlab{b}})]{mynka2026picard}
Vladimir Mynka.
\newblock Integral {P}icard lattices, {B}rauer--{M}anin obstructions, and
  orbifold covers of magic square surfaces.
\newblock Preprint, aiXiv:2612.04758 (certXiv:2612.00114v3), 14 December,
  2026{\natexlab{b}}.
\newblock URL \url{https://aixiv.online/abs/2612.04758}.

\bibitem[Northcott(1949)]{northcott1949}
Douglas~G. Northcott.
\newblock An inequality in the theory of arithmetic on algebraic varieties.
\newblock \emph{Mathematical Proceedings of the Cambridge Philosophical
  Society}, 45\penalty0 (4):\penalty0 502--509, 1949.
\newblock \doi{10.1017/S0305004100025202}.

\bibitem[{OpenAI}(2026{\natexlab{a}})]{openaimath2026}
{OpenAI}.
\newblock Mathematics repository with the {L}ean library {OAI}.
\newblock Software repository openai/math, directory lean/OAI; revision
  d8a83e95f278 of 14 December, 2026{\natexlab{a}}.
\newblock URL \url{https://github.com/openai/math}.

\bibitem[{OpenAI}(2026{\natexlab{b}})]{openaivojta2026}
{OpenAI}.
\newblock Vojta's conjecture and strong {B}ombieri--{L}ang.
\newblock Preprint, 11 December edition, repository openai/math at revision
  d8a83e95f278, 2026{\natexlab{b}}.
\newblock URL
  \url{https://github.com/openai/math/tree/d8a83e95f278/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026}.

\bibitem[Robertson(1996)]{robertson1996}
John~P. Robertson.
\newblock Magic squares of squares.
\newblock \emph{Mathematics Magazine}, 69\penalty0 (4):\penalty0 289--293,
  1996.
\newblock \doi{10.1080/0025570X.1996.11996457}.

\bibitem[Sernau(2026)]{sernau2026}
Luke Sernau.
\newblock abc, {R}iemann, {V}ojta and related theorems, in {L}ean 4.
\newblock Software repository abc-lean, written with Claude; revision
  6b1a33c1a329, 2026.
\newblock URL \url{https://github.com/lsernau/abc-lean}.
\newblock The proof is credited there to Alp{\"o}ge et al., with Claude, and
  the simplification to Luke Sernau, with Claude.

\bibitem[Sutherland(2026)]{sutherland2026vojta}
Andrew~V. Sutherland.
\newblock Vojta's conjecture and strong {B}ombieri--{L}ang: verification
  status.
\newblock Independent multi-kernel verification report (with Claude Code) on
  openai/math commit d8a83e95f278, MIT, updated 15 December, 2026.
\newblock URL \url{https://math.mit.edu/~drew/vojta/}.

\bibitem[{The mathlib Community}(2020)]{mathlib2020}
{The mathlib Community}.
\newblock The {L}ean mathematical library.
\newblock In \emph{Proceedings of the 9th ACM SIGPLAN International Conference
  on Certified Programs and Proofs}, pages 367--381. ACM, 2020.
\newblock \doi{10.1145/3372885.3373824}.

\end{thebibliography}

\end{document}